\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.88in,vmargin=0.84in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp divisibility for shifted coefficients of a path determinant},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\vP}{v_p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\top}
\newcommand{\ep}{\varepsilon}
\newcommand{\mult}[3]{T(#1;#2,#3)}
\begin{document}
\begin{center}
{\LARGE\bfseries Sharp divisibility for shifted coefficients\\[2pt] of a path determinant\par}
\vspace{7pt}
Sarvesh Kapre \quad December 15, 2026
\end{center}
\begin{abstract}
Fix a squarefree numerator over the reciprocal determinant of a path with loops.
Which power of a prime divides every coefficient with all indices divisible by that
prime? For each chain of $b$ singular runs of the numerator the answer gains
$b-\lfloor b/p\rfloor$ powers. We prove this for every prime, realize the minimum
with positive indices, and give a refinement for each fixed tuple of cut quotients.
For a supported numerator we prove a relative cubic congruence within each such
block when $p\ge5$. The global supercongruence for supported numerators already
follows from a more general public theorem.
\end{abstract}

\section{The minimum for a fixed pattern}
Let $A_{ij}=[|i-j|\le1]$ for $1\le i,j\le d$, $X=\operatorname{diag}(x_1,\ldots,x_d)$,
$D=\det(I-XA)$, and $G(N)=[x^N]D^{-1}$, with value zero at any negative index.
For a mask $\ep\in\{0,1\}^d$ write
\[
 C_p(n,\ep)=[x^{pn}]\frac{x^\ep}{D}=G(pn-\ep).
\]
A run is a maximal interval of ones. Call it \emph{singular} if its length is $2$
modulo $3$. Join two successive singular runs precisely when separated by a single
zero. Let $b_1,\ldots,b_s$ be the sizes of the resulting chains, counting isolated
singular runs as chains of size one. Put
\[
 h_p(\ep)=\sum_{\alpha=1}^s (b_\alpha-\lfloor b_\alpha/p\rfloor).
\]
\begin{theorem}\label{sharp}
For every prime $p$ and every mask,
$\min_{n\in\Z_{>0}^d}\vP C_p(n,\ep)=h_p(\ep)$.
The lower bound also holds for nonnegative indices, with $\vP(0)=+\infty$.
\end{theorem}
For example, $11011011011011$ has five singular runs in one chain.
At $p=5$ its minimum valuation is four. Doubling the middle separating zero
makes two chains, each shorter than five, raising the minimum to five.
For the unsplit chain take $n=(1,\ldots,1)$. The coefficient with
indices $5n-\ep$ has residue $4\cdot5^4$ modulo $5^5$. The interior low
digits forced at minimum valuation have the following pattern:
\[
\begin{array}{c|ccccc}
\text{run number}&1&2&3&4&5\\ \hline
\text{incoming digit}&0&1&2&3&4\\
\text{outgoing digit}&4&3&2&1&0
\end{array}
\]
Each run's digits sum to four. Across a separating zero, the outgoing digit
and the next incoming digit sum to five. Section 3 explains why this is the
only possibility at cost four.

The distinction comes from principal minors. An interval of length $\ell$ has
determinant $a_\ell$ with $a_0=a_1=1$ and $a_\ell=a_{\ell-1}-a_{\ell-2}$.
The principal minor for a mask is the product of these numbers over its runs.
Thus $x^\ep$ occurs in $D$ exactly when there is no singular run.
In particular Theorem~\ref{sharp} addresses patterns outside the support
condition of the totally unimodular congruence in [1].

\newpage
\section{Blocks of cut variables}
Set $\mult{L}{i}{j}=\binom Li\binom{L-i}j$, zero for infeasible parts.
MacMahon's master theorem gives
\[
 G(N)=\sum_{a_1,\ldots,a_{d-1}\ge0}
 \prod_{t=1}^d \mult{N_t}{a_{t-1}}{a_t},\qquad a_0=a_d=0.
\]
Indeed the coefficient counts choices from the row linear forms with row
and column sums both $N$. Across each cut, the counts going in opposite
directions must agree. The common count is $a_t$. The diagonal fills the rest.

Take $L=n-\ep\ge0$, put $m=p-1$, and group terms of $G(pL+m\ep)$ by
$a_t=p i_t+u_t$ with $0\le u_t<p$. Write $W$ for the product of the coarse
weights $\mult{L_t}{i_{t-1}}{i_t}$. If $W=0$, the whole block vanishes.
Otherwise write $F$ for the block sum divided by $W$, in the localization at $p$.
At a vertex abbreviate $i=i_{t-1}$, $j=i_t$, $k=L_t-i-j$, $L_t=i+j+k$.
The vertex matrix is
\[
 (F_z)_{uv}=\frac{\mult{pL_t+z}{pi+u}{pj+v}}{\mult{L_t}{i}{j}},
 \qquad O=F_0,\quad S=F_m .
\]
The normalized block $F$ is entry $00$ of the ordered product with $S$ on
ones and $O$ on zeros, allowing different parameters at each position.

\begin{lemma}\label{cost}
The entries are $p$-integral. Put $h=\lceil(u+v-z)/p\rceil$.
The entry vanishes if $k<h$. Otherwise its valuation is
$h+\vP(k(k-1)\cdots(k-h+1))$. Further,
\[
 O\equiv P=e_0 e_0^{\tr},\qquad
 S\equiv B,\quad B_{uv}=(-1)^u\binom{m-u}v\pmod p.
\]
\end{lemma}
\begin{proof}
The last part is $p(k-h)+w$ with $w=z-u-v+ph$ a digit. Separating the
multiples of $p$ in the factorials leaves precisely $p^h$ times the falling
factorial after coarse division. All remaining factors are units. For $h=0$,
complete blocks of units cancel modulo $p$, leaving $\mult{z}{u}{v}$.
Use $\binom{p-1}u\equiv(-1)^u$.
\end{proof}
On row polynomials $B$ acts by
$f(x)\mapsto(1+x)^m f(-1/(1+x))$. Squaring sends $x^u$ to
$(-1)^u x^{m-u}(1+x)^u$, and cubing gives $(-1)^m I$, equal to $I$ modulo
$p$ even at $p=2$. Thus a singular run matrix $R$ reduces to $B^2$, so
$R_{uv}$ is divisible by $p$ if $u+v<m$ and is $(-1)^u$ modulo $p$ on
the anti-diagonal.

\begin{theorem}\label{blocks}
For every feasible block, $\vP(F)\ge h_p(\ep)$. When $h_p(\ep)=0$ and
$p\ge5$, the stronger conclusion is $F\equiv1\pmod{p^3}$.
\end{theorem}

\newpage
\section{Proof of the lower bound and sharpness}
Include a fictitious $P$ at either end. For one chain of $b$ singular runs,
take the runs and all $b+1$ ordinary matrices immediately before, between
and after them. Distinct chains use disjoint sets of these matrices.
Expand this portion entry by entry, leaving each run already multiplied.
Write $u,v$ for its two incident digits and $r$ for the valuation of its
entry. For a nonzero summand we have
\[
 m\le u+v+pr \quad\hbox{at a singular run},\qquad
 u+v\le pr \quad\hbox{at an ordinary matrix}.
\]
Adding cancels the interior digits. The ordinary matrices also pay for
the two outside digits, so the sum of valuations is at least
$\lceil bm/p\rceil=b-\lfloor b/p\rfloor$. All other entries are integral.
This proves the first part of Theorem~\ref{blocks}, including $p=2,3$.
Multiplying by $W$ and summing gives the lower bound in Theorem~\ref{sharp}.

\paragraph{A group of exactly $p$ singular runs.}
Take zero coarse cuts and $L_t=0$ on the shifted vertices. Use $L_t=1$
at the $p-1$ separating ordinary vertices. Put zero digits at the two outside
ends. Attaining cost $p-1$ forces equality in every displayed inequality.
The run digits then add to $m$ (a positive $r$ is impossible). Neighboring
digits across an ordinary vertex add to a multiple of $p$. Consequently the
run inputs, starting at zero, increase by one modulo $p$. They are precisely
$0,1,\ldots,m$ in order, with outputs $m,m-1,\ldots,0$. This unique sequence
attains the bound: every anti-diagonal run entry is a unit and every interior
ordinary entry is $\binom pt$ for $1\le t<p$. The leading term cannot cancel.

\paragraph{A single run.}
For length $\ell\equiv2\pmod3$, start with all $L_t=0$, so the matrix is
$K^\ell$, $K_{uv}=\mult{m}{u}{v}$. If its $00$ entry is zero modulo $p^2$,
increase the first $L_t$ to one. The change of the first row is divisible by
$p$. Since $K^{\ell-1}e_0\equiv Be_0=((-1)^v)_v\bmod p$, the change of
the entry modulo $p^2$ is
\[
 \sum_{v=0}^m(-1)^v\left(\binom{2p-1}v-\binom mv\right)
 =(-1)^m\binom{2p-2}{p-1}.
\]
Its valuation is exactly one. This works also at $p=2$.

\paragraph{Putting the pieces together.}
Split each chain into groups of $p$ from the left and single remaining runs.
Use the constructions above. Give other shifted vertices $L_t=0$.
For each unused ordinary vertex put $L_t=p$ or $p^2$ according to the parity of
its position. At zero coarse cuts this last matrix has $00$ entry one. Every
other entry gains at least one extra power beyond its carry cost by
Lemma~\ref{cost}. A summand using such an entry therefore exceeds $h_p(\ep)$.
To leading order these vertices impose $P$. Each group and singleton now has
the stated valuation, and nonsingular runs contribute units.

\paragraph{Other blocks.}
Every positive coarse cut has an endpoint whose $L_t$ is $p$ or $p^2$
and whose other endpoint has smaller $L$. In fact consecutive unused ordinary
vertices alternate these two values. A separating vertex inside a group of $p$
meets only zeros in $L$, as does the next shifted vertex after an adjusted first
vertex. Hence the positive cut is strictly smaller than a pure power of $p$ at
one end. Its binomial factor, taken first at that end, is divisible by $p$.
All such blocks therefore vanish modulo $p^{h_p(\ep)+1}$.
The zero-quotient block attains the minimum, with $n=L+\ep>0$
coordinatewise. This finishes Theorem~\ref{sharp}.

\newpage

\section{Supported masks at the first scale}
Assume $p\ge5$ and no singular runs. Work modulo $p^3$. Here $B^3=I$
exactly. Let $c_u=\binom mu$, $s_u=(-1)^u$ and $w_0=0$,
$w_u=s_u/u$ for $u>0$. A run of length $\ell$ has baseline $B^\ell$ with
$00$ entry one. Define $E=(S-B)/p$ and $J=(O-P)/p$.
Expansion of the full product around its baselines leaves only terms
with at most two errors. The baseline contribution is one.

\paragraph{One error.}
A single $S-B$ appears between $e_0^\tr B^a$ and $B^b e_0$, with
$a+b\equiv0,2\pmod3$. The three possible left vectors are
$e_0^\tr,c^\tr,e_m^\tr$ and the right vectors are $e_0,s,e_m$.
For $O-P$ one can use only the first two on each side. Precisely these six
shifted and four ordinary projections agree with the baseline modulo
$p^3$ by Lemma~\ref{projection} below.

\paragraph{Why individual cuts matter.}
A congruence for the coefficient sums over all $i_t$. Here the $i_t$ stay fixed.
If $p^a$ divides $W$, then $p^{a+3}$ divides the difference between the fine
block and $W$. For instance, for two unshifted vertices, $n=(5,5)$,
$p=5$ and $i_1=1$, the assertion is
$\sum_{j=5}^9\binom{25}j^2\equiv25\bmod 5^5$.

\paragraph{First variations.}
All statements for the rest of this section about $E,J,B$ are over
$\mathbb F_p$. Then $c=s$, $B$ is symmetric since
$B_{uv}\equiv\mult m u v$, and
\[
 e_0^\tr B^a E\in\operatorname{span}(w^\tr B^{a+1}),\qquad
 E B^a e_0\in\operatorname{span}(B^{a+1} w),\quad a=0,1,2.
 \tag{1}
\]
Here are details. Put $H_u=\sum_{t=1}^u 1/t$. Reflection gives
$H_{m-u}=H_u$ in the field. The elementary alternating binomial sum
$\sum_{j=1}^n(-1)^j\binom nj/j=-H_n$ follows by integrating
$((1-x)^n-1)/x$. Consequently
\[
 (Bw)_u=-s_u H_u,\qquad (B^2w)_u=
 \begin{cases}-s_u/(u+1)&u<m,\\0&u=m.\end{cases}
\]
For the latter use the square substitution and
$\sum_{j=0}^u(-1)^j\binom uj/(j+1)=1/(u+1)$ for $u<m$.
At $u=m$ the answer is $H_m=0$.

\newpage
Splitting complete unit blocks and expanding the remaining factorials gives
\[
 S_{u0}\equiv c_u(1-piH_u-pkH_{m-u})\pmod{p^2}.
\]
Indeed a complete block $\prod_{t=1}^m(pz+t)$ is $m!$ modulo
$p^2$, since $H_m\equiv0\bmod p$, and a partial block of length $u$
has unit product $u!(1+pzH_u)$ to this precision. Since
$c_u\equiv s_u(1-pH_u)$, we get $Ee_0=(1+i+k)Bw$.
For $u>0$ the single carry gives
$S_{um}/p\equiv O_{u0}/p\equiv k\,m!/(u!(p-u)!)=-kw_u$
in the field. Thus $Ee_m=Je_0=-kw$, using the corners of
Lemma~\ref{projection} at zero.

The alternating identity (3) below for $q=p$ gives
$(Ss)_u/p\equiv-(j+k)s_u/(u+1)$ for $u<m$.
Since $Bs=e_m$ over the integers, the endpoint projection gives
$Es=(j+k)B^2w$. Likewise $Js=0$: at positive $u$ the right side
of (3) has an extra carry, or the row is zero. For the left projections
transpose and interchange $i,j$. Account for the baseline by
\[
 (B-B^\tr)/p\equiv H B-BH,\qquad H=\operatorname{diag}(H_u),
\]
which follows from the symmetry of $\operatorname{diag}(c_u/s_u)B$.
As $He_0=He_m=0$ and $Hs=-Bw$, this correction preserves the three
spans in (1). Transposition for $J$ is exact.

\paragraph{Two errors.}
An intervening $P$ separates the projections and the single-error result
applies on each side. Otherwise both errors are in one run or at its two
ordinary boundaries. By (1) each shifted error advances the exponent
on $w$ by one in place of its own baseline $B$. An ordinary error
contributes a multiple of $w$ with no advance, since its outside vector
is $e_0$ or $s$ modulo $p$. The contraction is thus a multiple of
$w^\tr B^\ell w$ for the intervening run of length $\ell$, including zero.
Both possible values vanish. We have
\[
 w^\tr w=\sum_{u=1}^m u^{-2}=0,\qquad
 w^\tr B w=-\sum_{u=1}^m H_u/u
 =-\tfrac12\left(H_m^2+\sum_{u=1}^m u^{-2}\right)=0 .
\]
The square sum vanishes by multiplying by a unit other than $\pm1$.
This proves the second part of Theorem~\ref{blocks} subject to the lemmas below.

\paragraph{Application to words.}
The generating function for words with successive letters equal or adjacent,
including the empty word, is
$\det(I-X(A-\mathrm{1}\mathrm{1}^\tr))/D$ by the matrix determinant lemma.
A singular interval has a null vector repeating $(1,-1,0)$ and ending in
$(1,-1)$, of sum zero. Extended by zeros within the selected minor,
it survives the rank-one change. Thus only supported masks occur.
Summing the first-scale blocks proves cubic scaling of the word count,
a consequence already covered globally at every level by [1].

\newpage
\section{An ordered product and ten local projections}
Let $q=p^r$, $p\ge5$, $r\ge1$. Say a family scales if the values at $q$
and $q/p$ agree modulo $q^3$.
\begin{lemma}\label{ordered}
For any square matrix $M(X)=I+AX+CX^2+\cdots$ over $\Z_p[[X]]$,
$\prod_{a=1}^{q-1} M(q/a)$ in increasing order scales. In particular so does
$\sum_{a=1}^{q-1}g(q/a)\prod_{t<a} f(q/t)$ if $f(0)=1$, $g(0)=0$,
by taking top row $(f,g)$ and bottom row $(0,1)$.
\end{lemma}
\begin{proof}
Write $H_j^*(b)=\sum_{1\le a<b,\,p\nmid a} a^{-j}$.
If $p^h\mid b$ with $h>0$, the sum for $j=2$ is zero modulo $p^h$ by
unit permutation in each complete block. Reflection $a\mapsto b-a$ then
gives $2H_1^*(b)\equiv-bH_2^*(b)\equiv0\bmod p^{2h}$.

The subproduct over multiples of $p$ is the lower-scale product. Move it
to the right. Each remaining factor is conjugated by the preceding
subproduct of the moved factors. Write $A_a,C_a$ for the resulting
conjugates. At an index $t$ divisible by $p$ with $h=\vP(t)$ their jumps
have valuations at least $2(r-h)$ and $r-h$ respectively, since
$[M(X),A]$ starts at order two and $[M(X),C]$ at order one.
All matrices used for conjugation are invertible over $\Z_p$.

Below, sums use only indices prime to $p$. Summation by parts, pairing
each jump at $t$ with $H_j^*(t)$, gives
\[
 U=\sum_{a<q} A_a/a\equiv0\bmod q^2,\qquad
 \sum_{a<q} C_a/a^2\equiv\sum_{a<q} A_a^2/a^2\equiv0\bmod q .
\]
For a unit $b<q$ the partial sum up to $b-1$ equals
$H_1^*(b)A_b$ modulo $q^2$ by the same jump estimate. Hence
$\sum_{a<b<q}[A_a,A_b]/(ab)\equiv0\bmod q^2$ by taking commutators
with $A_b/b$. Twice the ordered quadratic cross term before multiplying
by $q^2$ equals
$U^2-\sum A_a^2/a^2+\sum_{a<b}[A_a,A_b]/(ab)$.
It vanishes modulo $q$. Higher terms already contain $q^3$.
\end{proof}

Use the vertex matrices defined above with $q$ in place of $p$ and
$m=q-1$, with the same change for $c,s$. Write $L=i+j+k$.
\begin{lemma}\label{projection}
All ten of the following projections scale and equal one at $q=1$:
\[
 S_{00}, S_{m0}, S_{0m}, c^\tr S e_m, e_m^\tr S s, c^\tr S s,\qquad
 O_{00}, c^\tr O e_0, e_0^\tr O s, c^\tr O s .
\]
\end{lemma}
\begin{proof}
Write $D_0=\mult L i j$. Corners follow by dividing a product of two
binomials by $D_0$. For the additional left binomial boundary, Vandermonde
gives, for $z=0,m$,
\[
 D_0 c^\tr F_z e_z =
 \binom{qL+z}{qj+z}\binom{q(i+k+1)-1}{q(i+1)-1}. \tag{2}
\]
\newpage
In each of these products the binomials are $\binom{qa}{qb}$ times
factors independent of $q$, using
$\binom{qa-1}{qb}=(a-b)\binom{qa}{qb}/a$
or $\binom{qa-1}{qb-1}=b\binom{qa}{qb}/a$ when needed.
The relative Jacobsthal congruence [2, Lemma 5.1] makes the ratio
between scales one modulo $q^3$, with exact endpoint identities.
Each projection is one at $q=1$, so division by $D_0$ loses no precision.

For $N=q(j+k)+z-u>0$ the alternating binomial prefix formula gives
\[
 (F_zs)_u=\frac qN
 \left(j F_z(i,j,k)_{u0}+ k F_z(i,j+1,k-1)_{u0}\right). \tag{3}
\]
Omit the second term when $k=0$. Indeed the second binomial summed
over its digit becomes $\binom{N-1}{qj-1}+\binom{N-1}{q(j+1)-1}$,
using zero for negative lower indices. The ratio of coarse weights for
the second term is $k/(j+1)$.
At $u=z$, factor out the first normalized binomial. The other factor is
\[
 \frac{j R_q(j)+k R_q(j+1)}{j+k},\qquad
 R_q(b)=\binom{q(j+k)}{qb}/\binom{j+k}b .
\]
If $j+k=0$ it is simply one. Otherwise relative Jacobsthal gives an
extra $\vP(j+k)$ powers beyond $3r$ for the differences of $R_q$
(the ratios are units by induction), absorbing the division.

It remains to sum (3) against $c_u$ away from $u=z$. For either branch put
$J=j$ or $j+1$, $T=j+k+[z=m]$ for $q>1$, $K=T-J$.
With its integer prefactor $j$ or $k$ and its $00$ corner removed, the
summand has the form $g(q/a)\prod_{t<a}f(q/t)$ with
\[
 f(X)=\frac{(1-X)(1-KX)}{1+iX},\qquad
 g(X)=\begin{cases}
 -X/(1-TX)&z=m,\ a=u+1,\\
 KX^2(1-X)/((1-TX)(1+iX))&z=0,\ a=u .
 \end{cases}
\]
To see this, increasing the left digit by one at fixed right digit zero
changes $F_{u0}$ by the ratio of the remaining third part to $qi+u+1$.
Multiply these ratios up to $u$, insert $c_u$, then $q/N$.
For $z=0$ and $K=0$ the terms are zero (including empty rows).
For $z=m$ every retained branch has $K\ge1$.
The two formulas use $1\le a<q$, empty at $q=1$.
Lemma~\ref{ordered} and the corner congruences finish the proof.
\end{proof}

\section{Scope, checks and sources}
The projection lemma relates exact boundary sums. It does not imply
the same estimate for an arbitrary subblock. For example if
$U(a,b)=G(b,a,a,a,b)$, then $U(24,5)$ and $U(4,1)$ reduce to
$277$ and $27$ modulo $625$, respectively: the difference has valuation
three. Here the exterior multiplicities scale only from one to five.
This tests a stronger local estimate with unequal depths.

\newpage
\paragraph{How to test the sharp bound.}
The \href{https://github.com/sarveshkapre/discoveries/tree/24e49f9cb80453fe7d2f4c9a442fe85c9df0dc7e/solves/path-word-supercongruences}{proof package} provides the Lean sources, integer
calculations and run logs. The script \texttt{singular.py} constructs positive
witnesses, computes the complete sum without any digit restrictions, then
compares with the independently restricted zero-quotient sum. It checks every
nonempty mask width through 10, 9, 8 and 7 at $p=2,3,5,7$, respectively
(3,832 examples, including all-zero masks). It checks 42 longer configurations
and 1,250 additional quotient blocks, 968 with a nonunit coarse weight.
The following are the first chains in which joining runs saves a factor.
\[
\begin{array}{c|rrrrrr}
p&2&3&5&7&11&13\\ \hline
\text{runs of length two}&2&3&5&7&11&13\\
\text{valuation}&1&2&4&6&10&12\\
\text{unit modulo }p&1&2&4&6&10&12
\end{array}
\]
The last line also follows from the unique digit sequence, the
anti-diagonal signs and $\binom pt/p\equiv(-1)^{t-1}/t\bmod p$.
The script \texttt{verify\_shifts.py} checks the ten projections and
ordered products, and \texttt{check.py} verifies the local obstruction
by summing over the two interior cuts after Vandermonde contraction.

\paragraph{Formal scope.}
In Lean 4.33.1, \texttt{SingularRuns.lean} verifies the valuation bound for
a chain given the local estimates, its version with a leading ordinary
vertex, addition under matrix multiplication, and the forced digit
in the equality case. The realization, local estimates, ordered products
and cubic block argument are written proofs.
\texttt{PathDenominator.lean} verifies the full cubic tower for the
unshifted finite cut sum. The identification of that sum with a coefficient
is the written MacMahon step above. The separate finite checks and formal
reductions in the archive concern the original word problem.
They are not inputs to the proof of Theorem~\ref{sharp}.

\paragraph{Context and credit.}
Peter Bala posed the word problem in \href{https://oeis.org/A331562}{OEIS A331562}.
See \href{https://github.com/rbajaj5/a183068-supercongruence/blob/main/related-results/A331562UniformRationalDiagonal.md}{Bajaj's determinant reduction}
and \href{https://github.com/lefttosolve2/open-math-agents/issues/82750}{Olivier Roland's fixed-modulus result}
with an order-three operator. Sudharsan Rajendiran supplied the
\href{https://github.com/lefttosolve2/open-math-agents/pull/59311}{formal statement}
and Incrediblez7 a \href{https://github.com/lefttosolve2/open-math-agents/pull/178092}{last-departure reduction}.
No priority is claimed for global word congruences.

\smallskip
\noindent [1] \href{https://github.com/lefttosolve2/open-math-agents/blob/a927c766fca0c4eb0cf215e133b25ef7815a20d9/proofs/oeis-a331562.lean}{@antanairesis, Lean proof for A331562}, Left to Solve (2026).
The theorem \texttt{totally\_unimodular\_\allowbreak supercongruence} treats arbitrary multiplicities
and supported numerators at all levels.

\smallskip
\noindent [2] A. Straub, \href{https://arminstraub.com/downloads/pub/multivariateapery.pdf}{Multivariate Ap\'ery numbers and supercongruences of rational
functions}, Algebra \& Number Theory 8 (2014), 1985--2008.

\paragraph{Disclosure.}
Sarvesh Kapre directed the project. OpenAI Codex developed the arguments
including the singular-run bound and witnesses, wrote verification code and
Lean proofs, checked related results and drafted this preprint.
\end{document}